%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Ivan Blondin}, pdftitle={A spectral affine-collision proof of the integer sum-product bound},
  pdfsubject={Rational affine collision and the integer sum-product theorem},
  pdfkeywords={additive combinatorics, sum-product, affine collision, Lean}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\pos}{\Q_{>0}}
\newcommand{\card}[1]{\lvert#1\rvert}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{tr}
\DeclareMathOperator{\Info}{I}
\DeclareMathOperator{\KL}{D}
\newcommand{\shift}[1]{\tau_{#1}}
\title{A spectral affine-collision proof of the integer sum--product bound}
\author{Ivan Blondin\\Independent Researcher\\\small Corresponding author: \href{mailto:blondivan52@gmail.com}{\texttt{blondivan52@gmail.com}}}
\date{18 December 2026\\[2pt]\small Research manuscript; not peer reviewed}
\begin{document}
\maketitle
\noindent\small Original manuscript content: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Third-party material is not relicensed.\normalsize\par\medskip
\begin{abstract}
We present a proof of the integer sum--product bound through rational
affine collisions, together with a Lean formalization.
On Slopes, a failed physical collision estimate supplies one bounded-density
Fourier measure and genuine secants on many lines. Auxiliary arithmetic
bounds constrain residue fibers of those same secants. An absolute-value
stopping rule and triangular residue count then contradict the Fourier mass.
On Shifts, a walk on physical pairs produces injectively decodable Laurent
monomial records in a nondegenerate equation. We give the reduction from
both layouts to the integer bound, including the common-moment and cardinality
estimates. The arithmetic inputs are the standalone covering and Laurent
cancellation theorems used in Qiu's work, not his final affine estimates.
\end{abstract}
\input{sections/01-statements}
\input{sections/02-arithmetic}
\input{sections/03-slopes}
\input{sections/04-shifts}
\input{sections/05-reduction}
\input{sections/06-verification}
\appendix\input{sections/07-weighted-appendix}
\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: sections/01-statements.tex
\section{Statements and scope}\label{sec:statements}

For a finite set \(A\) write \(A+A=\{a+a':a,a'\in A\}\) and
\(AA=\{aa':a,a'\in A\}\). The integer two-fold problem goes back to
Erd\H{o}s and Szemer\'edi \cite{erdos-szemeredi-1983}. Here is the
exact endpoint of the pinned native certificate
\cite{affine-proof-baseline}, whose verification is described in
Section~\ref{sec:verification}.

\begin{theorem}[Integer sum--product bound]\label{thm:es}
For every real \(\varepsilon>0\) there is a constant \(c_\varepsilon>0\)
such that, for every nonempty finite \(A\subseteq\Z\),
\[
 \max\{\card{A+A},\card{AA}\}\ge c_\varepsilon\card A^{\,2-\varepsilon}.
\]
\end{theorem}

Throughout, \(\rho=1/300000\). Physical addresses are indexed objects, not
sets of their numerical label values. In an abelian group \(G\), written
additively regardless of the native operation in its coordinates, the
collision of a law \(\mu\) on addresses \(a\) with labels \(L(a)\in G\) is
\[
 e_m(\mu)=\Prb\!\left[\sum_{i=1}^{m}L(a_i)=\sum_{i=1}^{m}L(a_i')\right],
\]
where the two ordered lists are independent and every address is sampled
independently from \(\mu\). With \(\nu=L_*\mu\) this is
\(\norm{\nu^{*m}}_2^2\). Coincident image labels retain their full mass.
Logarithms are binary unless indicated otherwise.

\begin{definition}[The physical layouts]\label{def:layouts}\leavevmode
\begin{enumerate}
\item In \emph{Slopes} there are \(N\) distinct positive rational numbers
\(r\). Each \(r\) has \(N^2\) indexed rational points \(P=(x,y)\) on
\(y=rx+t_r\), with arbitrary \(t_r\in\Q\). The address maps to \(x\) and to
\(y\) are separately injective. The label is \((x,y,r)\), with two additive
coordinates and one multiplicative coordinate.
\item In \emph{Shifts} there are \(N\) distinct nonzero rational shifts \(h\)
and \(bN^2\) indexed positive rational pairs \((x,y)\) on each row,
with \(y=x+h\). The left and right endpoints together are injectively
indexed. There are \(1\le b\le N^B\) indexed positive rational gauges
\(c_1,\ldots,c_b\); each endpoint has one assigned gauge. The label is
\((h,x/c_{j(x)},y/c_{j(y)})\), with one additive coordinate and two
multiplicative coordinates.
\end{enumerate}
\end{definition}

\begin{theorem}[Fixed-moment affine collisions]\label{thm:ac}
For every pair of integers \(B,m\ge1\) there is \(N_0(B,m)\) such
that every \(N\ge N_0(B,m)\) and each layout in
Definition~\ref{def:layouts} admits an address law \(\mu\) satisfying
\(e_m(\mu)<N^{-2\rho m}\). In Slopes the law is the uniform law on all
physical addresses; in Shifts a uniform law on a single row suffices.
\end{theorem}

The original affine-collision premise asks, for each \(B\ge1\), for
arbitrarily large \emph{fixed} \(m\) satisfying the assertion, with a
common threshold for both layouts. Theorem~\ref{thm:ac} gives every
\(m\ge1\). Neither theorem limits heights, prime supports, or multiplicative
ranks. The distinctness conditions remain as stated.

\paragraph{Relation to earlier work.}
Qiu gives an earlier argument via two affine estimates
\cite{qiu-2026-v3}. Our dependency graph uses his standalone prime
sampling, digit profiling, congruence and monomial-count tools, not
either final affine estimate. His cumulative keys, valuation-gap codes
and low/high refinement are antecedents of the corresponding parts of
Section~\ref{sec:slopes}. The argument here changes the Slopes endgame:
it starts from the actual joint moment, keeps one common Fourier measure,
and pays for the union of frequency-dependent choices of cells before
applying orthogonality. The separate proof of Alp\"oge and an anonymous
collaborator is not an ingredient
\cite{alpoge-anonymous-2026-certificate,sutherland-2026-verification}.
No claim of priority for the integer bound is made.

%% file: sections/02-arithmetic.tex
\section{Arithmetic inputs and the sampled table}\label{sec:arith}

For a finite nonempty subset \(Z\) of an abelian group, a move \(g\)
is \emph{\(\theta\)-popular at scale \(N\)} if at least
\(N^{-\theta}\card Z\) elements of \(Z\) remain in \(Z\) under \(g\).
Popularity is unchanged under inversion. Use \(v_p(0)=+\infty\)
in all congruence conditions.

We use the following two arithmetic bounds. These forms correspond to the
pinned v11 \texttt{monomial\_count} and \texttt{UniformCount} interfaces
\cite{qiu-2026-v3,qiu-lean-v11}.
\begin{enumerate}
\item \textbf{Monomial records.} Fix \(J,t\), \(\theta\ge0\), \(\xi>0\),
and the number of terms in one nondegenerate equation. Let \(Z\subset\pos\)
be nonempty with \(\card Z\le N^J\). Consider a finite family of vectors
\(u\in\pos^t\) whose entries, after division by fixed positive normalizers
(one per slot), are \(\theta\)-popular on \(Z\).
Suppose a fixed record of Laurent monomials \(U_i(u)\) obeys
\(\sum_i a_iU_i(u)=1\) with fixed nonzero rational coefficients and
with no nonempty proper zero subsum of the terms and \(-1\).
Then there are at most \(N^{2t\theta+\xi}\) different records, for
all sufficiently large \(N\). The threshold is uniform in coefficients
and normalizers.
\item \textbf{Congruence count.} Fix \(J,t,\theta,\xi\) and positive \(C,c\).
Let \(Z\subset\pos\) be nonempty with \(\card Z\le N^J\). In a family of
positive rational vectors \(g\) of length \(t\), each slot has at most
\(M\ge1\) choices; after fixed positive normalizations per slot, all choices
are \(\theta\)-popular on \(Z\). A modulus has a finite prime support,
positive integer precisions \(d_p\) and weight \(W=\sum_p d_p\log p\).
Each \(g_j\) is supported on that prime set and
\(\sum_p |v_p(g_j)|\log p\le CW\).
For a fixed signed expression \(\sum_j\epsilon_jg_j-y\), with
\(\epsilon_j=\pm1\), count the vectors for which, on at least fraction
\(c\) of the weight, every entry is a unit and the expression has
valuation at least \(d_p\). The count is at most
\(M^{\lfloor t/2\rfloor}N^{2t\theta+\xi}\).
The exponent is independent of \(c\); the threshold need not be.
\end{enumerate}
Qiu's Proposition~7.1 and Theorem~9.1 give the respective mathematical
bounds. We use the v3 arithmetic route, in which the standalone
degree-one arithmetic-Jacobian input yields the common-prime-support
cover and Laurent cancellation \cite{qiu-2026-v3,openai-math-0a7d702}.
The Lean endpoint uses these two named auxiliary theorems from the pinned
v11 release rather than assuming a conjectural height input.

Here is the table form used below. Fix \(a=1/100\), \(\theta=1/100000\),
\(\eta=1/20000\), and a size exponent \(J\). Let \(E\) consist of at most
\(N\) distinct positive slopes, each \(\theta\)-popular on \(Z\subset\pos\),
with attached vectors \(\Delta(r)=(r u_r,u_r)\), \(u_r\ne0\).
The coordinates are respectively \(\eta\)-popular on nonempty rational sets
\(T,U\), and \(\card Z,\card T,\card U\le N^J\).
The relative table and digit-profile construction
\cite{qiu-2026-v3,qiu-lean-v11,affine-proof-baseline} gives constants
\(B_0,K\) \emph{before} the choice of a block count \(d\), test arity \(t\),
and small \(\beta>0\). After these are fixed, it gives \(C,c>0\) and
a uniform eventual threshold. The retained set \(E'\subseteq E\)
has size at least \(\card E\,N^{-4a-4\theta}\).
\begin{enumerate}
\item There are \(d\) blocks, each of at most \((B_0/d)\log N\)
rows and at most \(N^{a/4}\) rows. Row \(\ell\) specifies a modulus
\(P_\ell\) and a selected prime \(p_\ell\) in its support with positive
width \(w_\ell=d_{\ell,p_\ell}\). A positive integer \(q\le\beta\log N\)
controls the tests below.
\item The initial key is constant and the final key is injective.
Within a fixed starting key of block \(j\), two slopes have the same next
key if \(\abs{v_{p_\ell}(r)-v_{p_\ell}(r')}\le4(w_\ell-1)\) at
each row of the block. If all slope entries are equal, at every row in
the block their ratio is supported on that modulus and has weighted
valuation sum at most \(CW_\ell\).
\item There are at most \(K\) pairs of exact coordinate valuations
\((v_{p_\ell}(\Delta_1(r)),v_{p_\ell}(\Delta_2(r)))\) on \(E'\)
at each selected prime. These pairs determine the slope entries by
subtraction.
\item For every block, \(I\) a set of at least \(q\) rows in it, a
coordinate \(z\), and slopes \(e,b,r_1,\ldots,r_t\) in \(E'\), suppose
the test
\begin{equation}\label{eq:test}
 v_p(r_j)=v_p(e),\qquad
 v_p(z_{r_j}-z_b)\ge v_p(z_b)+d_{\ell,p}\quad(1\le j\le t)
\end{equation}
holds at each selected prime of \(I\). Then for some \(\ell\in I\)
it holds on a fraction at least \(c\) of that modulus's weight.
\end{enumerate}

The relative retention keeps the initial cloud potential in Qiu's
local sampling construction. The cloud has potential at least
\(\log\card E-(a+4\theta)\log N\) with penalty parameter \(a/(J+1)\);
the trace retains at least the exponential of this potential. The
coordinate digit profile, applied to the list of sampled primes,
costs at most \(N^{3a}\). These two quantitative inputs give the
combined loss without a finished affine estimate. In the online
transfer, the at most \(2\card E^{\,t+2}\le N^{t+3}\) test rules are
defined on the original labels. Multiply each rule's current weight
by \(L_0\) when it hits in a set of relative weight below \(L_0^{-1}\).
At each row the average incremental weight, over the row's modulus
measure, is at most the previous total. Select a prime with total
growth at most two. After at most \(B_0\log N\) rows, no rule has \(q\)
such hits when \(L_0^q>2^{B_0\log N}N^{t+3}\). Taking \(q\) of order
\(\beta\log N\) and sufficiently large fixed \(L_0\) gives the transfer
with \(c=L_0^{-1}\). In particular, its tests cover choices made after
sampling without enumerating the subsets themselves. All table
properties persist on subsets of \(E'\).

%% file: sections/03-slopes.tex
\section{Slopes from the auxiliary interfaces}\label{sec:slopes}

This section gives an implication with the sampled-table and congruence
interfaces of Section~\ref{sec:arith} as explicit premises. Merely
checking that implication does not discharge those premises. We record
the status of their substitution in Section~\ref{sec:verification}.

\subsection{The spectrum and genuine secants}

Fix \(m\ge1\) and suppose that the uniform Slopes law has
\(e_m\ge p^{2m}\) with \(p=N^{-\rho}\). Write
\(\nu_j=\nu^{*j}\), starting with the point mass at zero, and choose
\(0\le j<m\) with \(\norm{\nu_{j+1}}_2/\norm{\nu_j}_2\ge p\).
Put \(f=\nu_j/\norm{\nu_j}_2\), \(g=\nu_{j+1}/\norm{\nu_{j+1}}_2\).
Then \(\E_a\langle \shift{L(a)}f,g\rangle\ge p\).
The pairings lie between zero and one, so at least \(p/2\) of the
addresses have pairing at least \(p/2\). At least \(pN/4\) rows then
carry at least \(pN^2/4\) such addresses. On any such row the vector
averaging their translates of \(f\) has squared norm at least \(p^2/4\).
The diagonal among the ordered pairings has fraction at most
\(4/(pN^2)=o(p^2)\). A distinct pair on that row therefore has
self-correlation
\[
 c_r=\langle \shift{L(a)-L(a')}f,f\rangle\ge p^2/32 .
\]
The multiplier coordinate cancels; write the reversed planar
difference as \(\Delta(r)=(y-y',x-x')=(r(x-x'),x-x')\).
Both coordinates are nonzero. We obtain a fixed set \(E\) of at least
\(N^{1-2\rho}\) rows, with one actual secant on each.

For probability vectors \(A,B\), Cauchy--Schwarz gives
\((\sum_x\sqrt{A(x)B(x)})^2\le2\sum_x\min(A(x),B(x))\).
Projection does not decrease the overlap on the right. The pairing of
a good address therefore gives overlap at least \(p^2/8\) between its
translate of \(f^2\) and \(g^2\), and overlap at least \(p^2/16\) of its
translate of \((f^2+g^2)/2\) with itself. Project to the multiplier
coordinate. For the additive coordinates, the self-correlation \(c_r\)
gives overlap at least \(p^4/2048\) on the projections of \(f^2\).

If \(c_j(x)\) counts the original physical \(j\)-words at \(x\),
then \(f(x)^2=c_j(x)^2/S_j\), \(S_j=\sum_xc_j(x)^2\le N^{6j}\),
and \(2S_jS_{j+1}\) is a denominator for \((f^2+g^2)/2\).
Lift an integer-count law of total \(M\) to a set of size \(M\) by
replacing label \(x\) by \(x+iD_0\) in the additive case or by
\(xD_0^i\) in the multiplicative case. Choose \(D_0>1\) above the
support diameter or extreme ratio, respectively. Matching equal indices
witnesses the minimum-count overlap. With \(J=20(m+1)\), the resulting
sets have size at most \(N^J\). The multipliers are \(\theta\)-popular
and both additive moves are \(\eta\)-popular, since
\(p^2/16\ge N^{-\theta}\) and \(p^4/2048\ge p^6\ge N^{-\eta}\)
for large \(N\). The palettes use the same selected secants throughout.

The group generated by the label coordinates is free abelian of
finite rank (use rational additive generators and prime valuations).
A finite list of nonzero group differences is separated from zero by a
map to a finite cyclic group: choose an integer linear form nonzero on
the list and reduce modulo an integer greater than the absolute values
obtained. Include differences of convolution labels up to length \(m\),
tests for the self-correlations, and differences of secant sums of the
fixed lengths needed below. This finite reduction is chosen before
using any frequency. Write \(dw\) for the uniform frequency measure
and \(\chi_w(r)\) for the character of the tag of \(\Delta(r)\).
The measure \(d\sigma=|\widehat f|^2\,dw\) has mass one, density at most
\(\card{\supp f}\le N^J\), and secant bias
\(\int\operatorname{Re}\chi_w(r)\,d\sigma\ge N^{-3\rho}\).
For \(F\subseteq E\) set \(A_F=\sum_{r\in F}\chi_w(r)\). For even
\(t\) among the prescribed lengths, orthogonality and Jensen give
\begin{equation}\label{eq:lowermoment}
 \#\left\{(r_1,\ldots,r_t)\in F^t:
          \sum_{\nu=1}^t\epsilon_\nu\Delta(r_\nu)=0\right\}
 =\int |A_F|^t\,dw\ge N^{-J-\eta t}\card F^t
\end{equation}
for any fixed balanced signs. Here \(N^{-3\rho}\ge N^{-\eta}\).
This holds for every subset chosen later with the \emph{same} measure.

\subsection{Exact reading fibers}

Choose \(t=2^{k+1}\) with \(2^k\ge100(J+1)\) and an integer
\(D>10(J+1)\). After \(B_0,K\) of the table are fixed take
\(d\) with \(KB_0/d\le .002\), let \(\gamma=1/(200d)\), and let
\(\nu_0=\gamma/(10D)>0\). Then choose \(\beta>0\) so small that
among at most \(.002\log N\) tokens the subsets of size at most
\(4\beta\log N\) number at most \(N^{\nu_0}\). This follows from
the binomial entropy bound. Here a token is a row paired with
an occurring exact valuation pair; each row has at most \(K\)
tokens. Thus all choices precede \(C,c\) and the eventual thresholds.
Apply the table and clip to \(F\) of size \(\lfloor N^{.52}\rfloor\)
before looking at frequencies, using \(1-2\rho-4a-4\theta>.52\).

An exact cell \(W\) has fixed cumulative starting key and exact
valuation pairs of its block. Fix \(e\in W\), a coordinate \(z\),
and at least \(q\) rows \(I\) of the block. The reading \(\phi\) is
the quotient of the plane by the additive subgroup
\(v_{p_\ell}(z)\ge L_\ell+w_\ell\) for \(\ell\in I\), where
\(L_\ell=v_{p_\ell}(z_e)\). Fix a nonempty reading fiber in \(W\)
of size \(M\) and choose \(b\) in it. At all rows in \(I\)
its tuples pass \eqref{eq:test}: the slope valuations are those
of \(e\) and \(z_r-z_b\) meets the reading precision.
For the opposite coordinate \(y\) put
\[
 (g_r,A)=
 \begin{cases}
 (e/r,z_b/e),&z=\Delta_1,\\
 (r/e,e z_b),&z=\Delta_2 ,
 \end{cases}
 \qquad y_r/A=g_r z_r/z_b .
\]
The \(g_r\) are distinct, have the table's residual support and weight
bound, and normalize to \(1/r\) or \(r\). On tested primes \(g_r\) is
a unit and congruent to \(y_r/A\) at the required precision. An actual
balanced planar equality gives the signed congruence to zero.
The sign of \(z_b\) is immaterial. The transferred test proves this
on weight fraction \(c\) in a row of \(I\) that may depend on the tuple.
Applying the congruence count with \(\xi=a/4\) and paying at most
\(N^{a/4}\) choices of that row gives
\[
 N^{-J-\eta t}M^t\le M^{t/2}N^{2t\theta+a/2}.
\]
The chosen \(t\) ensures \(J+\eta t+2t\theta+a/2\le.1(t/2)\),
so every reading fiber in \(W\) has size at most \(N^{.1}\).

\subsection{Stopped sums, separation, and decoding}

The first-moment bias and \(|A_F|\le\card F\) yield an event
\(G\) of \(\sigma\)-mass at least \(N^{-4\rho}\) on which
\(|A_F|\ge N^{.519}\): use threshold \(N^{-3\rho}\card F/2\) and
\(\card F\ge N^{.52}/2\). At a frequency in \(G\) descend the tree
of cumulative keys while some child has absolute sum at least
\(N^{-\gamma}\) times its parent's. Every visited sum is at least
\(N^{.514}\) since \(d\gamma=.005\). Final injectivity prevents
descent to the bottom. A node has at most \(N^{.002}\) children,
as exact valuation patterns fix the next key. Children of absolute
sum below \(N^{.505}\) contribute at most \(N^{.507}\). The stopping
condition thus gives at least \(N^\gamma/2\) larger children.
Splitting each into at most \(N^{.002}\) exact cells gives one cell
of absolute sum at least \(N^{.503}\) per such child. This uses the
triangle inequality, not any common phase. Choose one representative
per cell, with distinct next keys.

Two representatives are near when each of the four oriented coordinate
gaps of length at least \(w_\ell\) occurs on fewer than \(q\) rows.
Relative to a fixed representative, encode a near one by its own
tokens on the union of exceptional rows. Two equal codes give equal
entries on the exceptional rows; elsewhere each coordinate differs
from the reference by at most \(w_\ell-1\). Their slope entries
differ by at most \(4(w_\ell-1)\) everywhere. The next-key rule
gives equality, hence each representative has at most
\(B_1\le N^{\nu_0}\) near neighbors.

A non-near pair has a code consisting of a coordinate and \(q\) high
tokens. The high-token valuations give the thresholds; a low member
has valuations at most threshold minus width on these rows. There are
at most \(C_1\le2N^{\nu_0}\) codes, each defining disjoint low and high
classes. Among \(s\) remaining representatives at least \(s(s-B_1)/2\)
unordered pairs are non-near. If all codes with nonempty low side had
at most \(u\) high members, at most \(sC_1u\) pairs would be separated.
So \(s>B_1+2C_1u\) permits choosing a low member and retaining more
than \(u\) high ones. Starting with \(b(0)=B_1\) and
\(b(i+1)=B_1+2C_1 b(i)\), the necessary budget satisfies
\(b(D)\le B_1(2C_1+1)^D\le N^{(2D+1)\nu_0}<N^\gamma/2\).
This selects \(D\) cells, each preceding reading killing every point
of every later cell by the exact cell valuations. Earlier high
conditions persist under subsequent restrictions.

At a fixed block start, at most \(N^{.006}\) cumulative-key parts
have size at least \(N^{.514}\); each yields at most \(N^{.002}\)
exact cells. Across the fixed number of blocks a static catalogue
of size at most \(N^{.012}\) contains every selected cell. For
each ordered list of \(D\) cells admitting triangular readings,
orthogonality of the tags gives
\[
 \int\prod_{i=1}^D |A_{W_i}|^2\,dw
 =\#\{(\mathbf r,\mathbf s):r_i,s_i\in W_i,\
                    \textstyle\sum_i\Delta(r_i)=\sum_i\Delta(s_i)\}
 \le N^{(.52+.1)D}.
\]
Indeed there are at most \(N^{.52D}\) right lists; decode the left
successively using the current reading after subtracting previous
entries. Later cells vanish and each fiber has at most \(N^{.1}\)
options. The event that every cell sum in a given list exceeds
\(N^{.501}\) costs at most \(N^{-(1.002-.620)D}\) of uniform
frequency measure. The union over at most \(N^{.012D}\) lists,
charged once for the spectral density, gives
\(N^{-4\rho}\le \sigma(G)\le N^{J-.370D}\), impossible.
This proves the Slopes implication at the original fixed \(m\)
under the stated inputs.

%% file: sections/04-shifts.tex
\section{Shifts from the monomial-record bound}\label{sec:shifts}

We prove the Shifts assertion as an implication from the monomial-record
bound of Section~\ref{sec:arith}. Fix a row of shift \(h\ne0\). On the
uniform row law its additive coordinate is constant and does not affect a
collision. Apply the two-coordinate convolution ratio calculation to the
normalized endpoints. If the row fails, \(e_m\ge p^{2m}\) with
\(p=N^{-\rho}\), at least \(p/2\) of its physical edges have pairing
at least \(p/2\) for the same two normalized convolution vectors.
The square-law projection yields overlap at least \(p^2/16\) for each
endpoint move on the corresponding one-coordinate projected law.

Let \(L=bN^2\le N^{B+2}\) be the number of row addresses. Exact counts
give a denominator at most \(2L^{4m-2}\) for each projection. Form their
product law, push it to the multiplicative group by \((u,v)\mapsto uv\),
and lift integer counts as before. Acting in just one factor witnesses
the same overlap before pushforward, so both types of good endpoints
are \(\theta\)-popular on this one positive set \(Z\), where
\(\theta=1/100000\) and \(\card Z\le N^{10(B+2)(m+1)}\) for large \(N\).

Make a bipartite multigraph on the two copies of the \(b\) gauge indices,
keeping the \(s\ge (p/2)bN^2\) good physical edges. Iteratively delete
vertices of current degree below \(s/(4b)\). The deletion loses at most
\(s/2\) edges, so a nonempty graph of minimum degree at least \(s/(4b)\)
remains after ignoring inactive vertices. Starting at a fixed left
vertex, walk \(q=B+2\) steps through this graph. In each traversal
write \(u_i,v_i\) for the normalized departure and arrival endpoints,
\(\epsilon_i=(-1)^{i+1}\), and \(C_i\) for the gauge of the current
vertex divided by \(h\). The edge equation is
\begin{equation}\label{eq:gaugerecur}
 C_i=(u_i C_{i-1}+\epsilon_i)/v_i .
\end{equation}
This holds for either sign of \(h\), with nonzero \(C_i\).

Expand the current \(C_i\) recursively as a sum, starting with the
one term \(C_0\). Require no nonempty zero subsum. Given a valid history,
the old terms at the next step are multiplied by \(u_i/v_i\); only
a sum including the new term \(\epsilon_i/v_i\) can vanish.
For each nonempty sum \(S\) of the old terms this prescribes
\(u_i=-\epsilon_i/S\). There are at most \(2^i\) exclusions, and each
removes at most one edge at the known gauge vertex: the raw endpoints
are injective and division by a fixed gauge preserves injectivity.
There are thus at least \(N^{2-\rho}/16\) valid continuations at
each of the fixed \(q\) steps for large \(N\). At most \(b\) terminal
vertices are possible, so fix one carrying
\[
 M\ \ge\ b^{-1}(N^{2-\rho}/16)^q
\]
walks, with scaled gauge \(C_q=D\) fixed. For the \(2q\)-vector
of traversed normalized values use the Laurent record
\[
 U_0=\prod_i u_i/v_i,\qquad
 U_i=v_i^{-1}\prod_{j>i}u_j/v_j\quad(1\le i\le q).
\]
Equation \eqref{eq:gaugerecur} gives
\((C_0/D)U_0+\sum_i(\epsilon_i/D)U_i=1\).
No nonempty proper subsum of these terms and \(-1\) vanishes:
for a subsum without \(-1\) use the maintained condition, and for
one with \(-1\) use its complement. Ordered records recover ordered
walks: \(u_1=U_0/U_1\) and \(u_i=v_{i-1}U_{i-1}/U_i\) thereafter,
and at the current vertex \(u_i\) determines the physical edge and
\(v_i\). All record variables are popular on the one set \(Z\).
Thus the monomial bound with \(t=2q\), \(\xi=1\), gives
\(M\le N^{4q\theta+1}\), whereas
\((2-\rho)q-B>4q\theta+1\). This contradicts large \(N\).

The argument applies to a fixed row, with the size threshold uniform
in the rational data and in \(b\le N^B\). For the original Shifts
assertion one only needs a single eligible row. To use its law on all
physical addresses, put zero mass off that row; no labels or sample
multiplicities are changed. Under the named interfaces the maximum of
the two layout thresholds then works for the very same fixed \(m\).

%% file: sections/05-reduction.tex
\section{From affine collisions to the integer bound}\label{sec:reduction}

This section is an elementary implication from the original affine-collision
premise. In particular it uses no congruence, fixed-difference or
intersection estimate. We work first with a finite \(A\subset\pos\).

\begin{lemma}[Common returns]\label{lem:returns}
Suppose every label in a layout translates or multiplies at least a
fraction \(u\) of one finite nonempty set \(W\) in its label group back
into \(W\). For every law on the layout, \(e_m\ge u^{2m}/\card W\).
\end{lemma}
\begin{proof}
For a move, restrict its translation matrix to \(W\), and average these
matrices with the address law to obtain \(K\). Pairing \(K\) with the
constant unit vector gives at least \(u\); hence
\(\Tr((KK^\mathsf{T})^m)\ge u^{2m}\) by singular values.
On expansion each trace counts starting vertices of an alternating closed
walk for a fixed pair of independently sampled words. In the abelian
label group closure implies equality of their labels, and there are at
most \(\card W\) possible starts. This gives the inequality.
\end{proof}

When multiplying return fractions for simultaneous moves we may take
Cartesian products, push the uniform law along the indicated sum or
product homomorphism, and lift its integer counts. In the projection,
every surviving source tuple has a distinct destination tuple under
the move, so minimum-count overlap retains the same lower bound.
This construction works for all moves with that same fixed homomorphism.

\subsection{One retained graph for both operations}\label{sec:reduction-smoothing}

Put \(n=\card A\) and fix \(0<\delta<\min(1,\varepsilon)\), taking
\(\delta\) to be the reciprocal of an integer if desired. Set
\[
 \lambda=\delta/16,\quad \gamma=\delta^2/10^8,\quad
 s=\lceil1024/\gamma\rceil,\quad J=2^{s+1},\quad
 k=\lceil4/\delta\rceil,\quad B=\lceil8/\delta\rceil,\quad
 N=\lfloor n^{3\lambda}\rfloor .
\]
Suppose both \(\card{A+A},\card{AA}\le n^{2-\delta}\).
We first retain at least \(n^2/2\) of the physical ordered pairs
\(A^2\), and group separately for the two operations.

For either operation \(\circ\), take \(M=2^t\) independent uniform
ordered pairs \((U_i,V_i)\) and outputs \(S_i=U_i\circ V_i\). Let \(h_t\)
be the entropy of the aggregate of \(2^t\) independent uniform elements.
Let \(b_i\) be the entropy of the first-coordinate aggregate conditional
on \(S_1,\ldots,S_i\), with \(b_0=0\). The two half aggregates determine
one another given their combined aggregate. Independence of the halves
gives \(b_M\le2h_t-h_{t+1}\). Summing after division by \(2^t\)
telescopes to at most \(2\log n\) for each operation. Choose a common
\(t<s\) with \((b_M^++b_M^\times)/M\le4\log n/s\).
At step \(i\) let \(R=(S_1,\ldots,S_{i-1})\), let \(W\) be the previous
first-coordinate aggregate, \(e=(U_i,V_i)\), and \(Y=U_i\circ W\).
Independence of \(e\) from the past gives
\[
 \Info(e;Y\mid R,S_i)
 =H(Y\mid R,S_i)-H(Y\mid R,S_i,e)=b_i-b_{i-1}.
\]
Thus choose one index with sum of the two informations at most
\(4\log n/s\). Each information is an expectation of the divergence
between the conditional laws of \(Y\) given \(R,e\) and given \(R,S_i\).
Average over the same list of past actual pairs for both operations
and fix a realization for which the sum of those conditional mean
divergences is at most \(4\log n/s\). Only the respective past output
lists are substituted into the conditional laws, and the current edge
still ranges uniformly over \(A^2\). By Markov, at least half the edges
have both divergences at most \(\gamma\log n/8\); keep these as \(E\).

For a fixed output and operation the first law is the translate by
\(u=U_i\) of one common past conditional law, written \(P_u\);
the second law is one common \(Q\). Remove from \(P_u\) the atoms
where \(P_u>n^\gamma Q\). The expected positive log ratio under \(P_u\)
is at most its divergence plus one bit, since
\(x\log(1/x)\le1\) for \(0<x\le1\). The remaining submeasure \(F_e\)
has mass at least \(1/2\) for large \(n\), and \(F_e\le P_u,n^\gamma Q\).

Lift the past conditional law using counts of possible past pairs.
Its total denominator is at most \(n^{2(i-1)}\). Join edges within
one output if their first-coordinate difference or ratio returns at least
fraction \(n^{-3\gamma}\) on this lifted set. For an independent family
of \(q\) edges its \(P_u\) laws have pairwise overlap below
\(n^{-3\gamma}\), by the lift. Cauchy--Schwarz gives
\[
 \frac{q^2}{4}\le
 \sum_{Q>0}\frac{(\sum_e F_e)^2}{Q}
 \le q n^\gamma+q^2 n^{-\gamma}.
\]
The diagonal uses \(F_e^2/Q\le n^\gamma F_e\); off the diagonal
\(F_e F_{e'}/Q\le n^{2\gamma}\min(P_u,P_{u'})\) suffices.
Hence \(q\le8n^\gamma\le n^\lambda\) for large \(n\).
Assign each edge to a neighboring center of a maximal independent
family or to itself. Two moves through its center give cost \(6\gamma\)
on the lifted two-factor sum or product law. Consequently for
each sum and separately for each product there are at most \(n^\lambda\)
groups on \(E\), with first-coordinate moves popular at cost
\(6\gamma\) on common sets \(T,Z\) respectively of size at most \(n^J\).
Indeed the doubled denominator is at most \(n^{4(i-1)}\le n^J\).
No requirement that the two groupings coincide has been imposed.

\subsection{Gauges, pruning, and the stationary comparison}

Let \(H,R\) denote all such moves on \(T,Z\) restricted to \(A-A,A/A\)
respectively. They are inverse closed and contain the identity
of the appropriate group. Use balls \(B(y)=A\cap yR\) for \(y\in A\).
Partition partners into \(O_\delta(1)\) bins
\(n^\mu\le\card{B(y)}\le n^{\mu+\lambda}\) with \(\mu\) a
nonnegative multiple of \(\lambda\). Keep a bin \(D\) meeting the most
edges of \(E\) in the second coordinate. Delete first-coordinate
rows with fewer than \(n^{1-\lambda}\) edges. The remaining graph \(F\)
has \(\card F\gg_\delta n^2\) since the deletion loses at most
\(n^{2-\lambda}\) edges. A maximal family of disjoint full balls
centered in \(D\) has \(b\le n^{1-\mu}\) positive centers \(c_j\).
Assign each partner \(y\in D\) a center with which its ball meets,
giving \(y/c_{j(y)}\in RR\). Also
\[
 d_R(r)=\card{\{y\in D:y/r\in D\}},\qquad
 \sum_{r\in R}d_R(r)\le n^{1+\mu+\lambda}.
\]
The latter inequality counts partners of each \(y\) inside its ball.
The floor in \(N\) permits \(b\le n\le N^B\) for large \(n\), since
\(3\lambda B\ge3/2\).

Call \(h\in H\setminus\{0\}\) bad if
\(\card{D\cap(D+h)}>8bN^3\). If at least \(N\) are bad, choose
\(N\) of them and \(bN^2\) pairs per shift greedily. Fewer than
\(2bN^3\) previously used endpoints exclude fewer than \(4bN^3\)
pairs of a given shift. This gives the Shifts layout with all endpoints
positive and distinct, and the assigned gauges just constructed.
Otherwise delete all bad shifts in the walk below.

From a row \(x\) of positive degree choose a uniform \(F\)-edge incident
to it, then choose a uniform edge in its restricted sum or product
group. Move to that edge's first coordinate. Fail when the group
has size below \(n^{\delta-2\lambda}\); on sum steps also fail on
self-transitions and the deleted shifts. Write \(P,M\) for the resulting
sum and product steps. The unpruned kernels are reversible for
\(\pi(x)=\deg_F(x)/\card F\): an ordered pair of edges of a common group
has stationary weight \(1/(\card F\,\text{group size})\), symmetric in
the two edges. From \(\pi\), the loss in small groups is at most
\(n^{2-\delta}n^\lambda n^{\delta-2\lambda}/\card F=o(1)\).
A given partner determines at most one edge in a fixed output for a
specified new first coordinate. Thus sum self-transitions cost at most
\(n^{-\delta+2\lambda}\) after removing small groups. Any specified
shift costs at most \(n^{-\delta+3\lambda}\) per row, from at most
\(n\) partners and the lower bounds on degree and group size. Removing
fewer than \(N\) bad shifts costs \(o(1)\) per step.

On surviving transitions a displacement \(h\) determines the next
partner \(y-h\), and a ratio \(r\) determines \(y/r\). Counting only
the eligible partners gives
\begin{equation}\label{eq:walkrates}
 \begin{split}
 P(x,x+h)&\le 8N^3 n^{-\delta-\mu+3\lambda},\\
 M(x,rx)&\le w(r):=d_R(r)n^{-1-\delta+3\lambda},\\
 \max_r w(r)&\le n^{-\delta+3\lambda},\qquad
 \sum_r w(r)\le n^{\mu-\delta+4\lambda}.
 \end{split}
\end{equation}

\subsection{History-dependent censoring and layout extraction}

Take \(k\) rounds, each consisting of product then sum. At a multiplier
history define \(V_0=\{0\}\), \(V_i=r_iV_{i-1}+H\).
Before step \(i\) call \(r\in R\) bad if some \(z\) has more than
\(4N^3\) representations \(rv+h=z\) on \(V_{i-1}\times H\).
If at least \(N\) are bad at a surviving history, choose \(N\)
distinct slopes with one target \(z\) each. The corresponding pairs
\((v,-h)\) are on \(y=rv-z\). Greedily choose \(N^2\) points per
line with separate global injectivity: each earlier choice forbids
at most two points on any of these lines because \(r>0\).
Fewer than \(2N^3\) exclusions occur at any selection. This is the
original Slopes layout, and it comes from the same common move sets.

Otherwise at each history delete fewer than \(N\) bad multipliers
at cost at most \(N\max w=o(1)\) per product step. Starting from \(\pi\),
the surviving marginal remains dominated by \(\pi\) at every time.
Indeed applying an uncensored stationary kernel preserves domination,
and even history-dependent deletion can only decrease each destination
marginal. Hence the stationary-average small-group losses remain
valid at all times. All losses together over the fixed \(2k\) steps
are \(o(1)\), and the walk survives with probability \(1-o(1)\).

For a fixed start, end and multiplier list subtract the dilated
start from the end. At each backward residual step there are at most
\(4N^3\) predecessor/shift pairs. This costs at most \((4N^3)^k\)
paths; a residual choice together with the start and multiplier list
determines the first-coordinate path. Sum their probabilities with
\eqref{eq:walkrates}, first over all multiplier lists, then over at
most \(n\) possible endpoints. The survival probability is at most
\[
 n\bigl(32N^6 n^{-2\delta+7\lambda}\bigr)^k
 \le 32^k n^{1-7k\lambda}=o(1),
\]
since \(k\lambda\ge1/4\). This contradicts the lower bound. Therefore
a genuine physical layout of one of the two kinds exists.

\subsection{One fixed moment and the integer conclusion}

In Slopes each first coordinate comes from \(V_{i-1}\), hence is a
linear combination of \(i-1\) elements of \(H\) with fixed history
coefficients. Use the count lift of that linear form on \(T^{i-1}\)
(a singleton if \(i=1\)), together with \(T\) for \(-h\) and \(Z\)
for \(r\). In Shifts use \(T\) for the shift and two copies of the
product lift of \(Z^2\) for the normalized endpoints in \(RR\).
These choices give one common set of size at most \(n^{(k+1)J}\)
with return fraction at least \(n^{-6(k+1)\gamma}\) for every label
of the extracted layout, since \(k+1\ge5\).
For \(0<\delta<1\) we have
\(6(k+1)\gamma\le36\delta/10^8<3\lambda\rho\).
The original AC premise therefore lets us fix a moment \(m\) obeying
\begin{equation}\label{eq:board-margin}
 12(k+1)\gamma+(k+1)J/m<6\lambda\rho .
\end{equation}
Only now let \(n\) tend to infinity. By Lemma~\ref{lem:returns} every
law in either extracted layout has collision
at least \(n^{-12m(k+1)\gamma-(k+1)J}>N^{-2\rho m}\) for large
\(n\), since \(\log N/\log n\to3\lambda\). This violates the strict
AC bound at the chosen moment and excludes the simultaneous deficits.

For finite positive sets, this gives the desired bound for large
\(n\) since \(\delta<\varepsilon\), and a smaller positive constant
absorbs bounded cardinalities. For signed integers and \(n\ge2\),
some positive or negative part has cardinality \(k'\ge n/3\).
Negating the latter part if needed preserves the cardinality of both
two-fold images. Those cardinalities do not exceed the corresponding
cardinalities for \(A\). For \(0<\varepsilon<1\) the loss is at most
\(3^{2-\varepsilon}\le9\), and \(n=1\) is immediate.
For \(\varepsilon\ge1\) a fixed translate already gives
\(\card{A+A}\ge n\). This proves the claimed integer bound
\emph{from the original AC premise}. The mathematical inputs
for that premise have been isolated in Sections~\ref{sec:arith}--\ref{sec:shifts}.

%% file: sections/06-verification.tex
\section{Formal verification in Lean}\label{sec:verification}

The layout arguments take the named arithmetic interfaces of
Section~\ref{sec:arith} as inputs, and the integer reduction takes
the affine-collision assertion as input. For the complete certificate
these inputs are supplied by checked proofs. Qiu's prime-covering and
Laurent-cancellation theorems supply the congruence bound; prime
covering also supplies the monomial count. The sampling and
digit-profile adapters are finite. The resulting Slopes and
Shifts theorems are combined at a common fixed moment. No arithmetic
interface, affine-collision hypothesis, or external sum--product
conclusion is an assumption of the integer theorem.

The comparison source is revision
\href{https://github.com/redlydi/Erdos-Sum-Product-Research/tree/856869244f76ae1c922bcdc788384b4d623ff551}{\texttt{856869244f76}}
\cite{affine-proof-baseline}. The replay configuration specifies Lean
4.34.1 \cite{lean4-2021}, Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/d13f23b723b8a846827a245b89c10fc7d3f11612}{\texttt{d13f23b723b8}}
\cite{mathlib-2020}, and Qiu v11 at
\href{https://github.com/jxzd123452/erdos-52-lean/tree/67a22bf6cdb6f6bd178eb767e6d0948750d474d6}{\texttt{67a22bf6cdb6}}
\cite{qiu-lean-v11}. In the reorganized repository, the root
\texttt{lake-manifest.json} fixes the dependency revisions, and
\texttt{SOURCE.sha256} records the Lean source inventory.

The baseline workflow \cite{affine-proof-verification} records exact-type
checks and a transitive proof audit. The corresponding declarations
in the current interface are
\begin{flushleft}
\nolinkurl{AffineCollision.affineCollision_closed}\\
\nolinkurl{SumProduct.erdos_szemeredi_integers}\\
\nolinkurl{SumProduct.erdos_szemeredi_positive_integers}
\end{flushleft}
For these three conclusions the baseline traversed \(110\,482\), \(111\,163\),
and \(111\,164\) declarations, respectively. The permitted axioms are
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound};
the audit also verifies use of the required proof path and exclusion of
finished external estimates. The current verification procedure is
described in the repository's verification and reproducibility notes.
These checks concern the precise formal types, not arbitrary variants
of the layouts or the validity of every statement of exposition.

\subsection{Acknowledgments and AI disclosure}
The external mathematical and software inputs are attributed in
Section~\ref{sec:arith} and in the bibliography. AI systems provided
substantial assistance with mathematical exploration, proof
development, formalization, technical verification, and preparation of
this manuscript. No independent human peer review of this edition has
been verified. A machine certificate does not establish research
priority or certify the correspondence of every passage of prose to
its formal counterpart.

%% file: sections/07-weighted-appendix.tex
\section{The weighted graph-to-board certificate}
\label{app:weighted-certificate}

This appendix records the finite witness bookkeeping behind
Section~\ref{sec:reduction}. For a finite set \(A\subset\pos\), write \(n=|A|\).
Throughout, a graph edge is an actual ordered pair of elements of \(A\), not a
pair of independently chosen representatives of labels. We distinguish the
scalar return sets \(T_0,Z_0\) from the graph's move palettes \(H,R\).

\subsection{One common past, two actual edge partitions}

Let \(\delta=1/b_0<\varepsilon\) for an integer \(b_0>1\), and set
\(\lambda=\delta/16\) and \(\gamma=\delta^2/10^8\).
The certificate uses natural logarithms, an integer \(s>32/\gamma\),
\(J=2^s\), \(T_{\rm sm}=\gamma\log n\), and \(K=T_{\rm sm}/4\). For all
sufficiently large \(n\),
\[
 \frac{4\log n}{s}\le \frac K2,\qquad K+1\le T_{\rm sm}/2,\qquad
 8\le e^{T_{\rm sm}},\qquad 8e^{T_{\rm sm}}\le n^\lambda.
\]
Use either the identity into the additive rationals or the identity into the
group of positive rational units, written additively. For such an injection
\(f\), let \(S_\ell=\sum_{j=1}^{\ell} f(a_j)\) and observe the list
\(O_\ell=(f(a_j)+f(b_j))_{j\le\ell}\), where the \(a_j,b_j\) are
independent uniform elements of \(A\). Write \(h_f(t)\) for
the Shannon entropy \(H(S_{2^t})\), and \(c_f(\ell)=H(S_\ell\mid O_\ell)\).
Coarsening \(O_\ell\) to \(S_\ell+\sum_j f(b_j)\) gives
\[
 c_f(2^t)\le 2h_f(t)-h_f(t+1).
\]
Here the right-hand side is the entropy of \((S_\ell,\sum_j f(b_j))\)
minus that of their sum, with \(\ell=2^t\). Dividing by \(2^t\) telescopes
in \(t\), and \(h_f(0)=\log n\). Summing for the two operations gives a common
\(t<s\) for which the sum of the two conditional entropies divided by \(2^t\)
is at most \(4\log n/s\).

For each operation the increment \(c_f(i+1)-c_f(i)\) is the mean
\(\KL(p_e\|Q_{o(e)})\), first over an actual length-\(i\) past and then over
the independent current edge \(e=(a,b)\); \(o(e)=f(a)+f(b)\).
Here \(p_e\) is the law of \(S_i\) given the observed past, translated by
\(f(a)\), and \(Q_{o(e)}\) is the mixture of these laws over the full current
output fiber. Telescoping the increments and averaging selects a common
\(i<2^t\) and the very same physical past for both operations. The two
nonnegative divergences have combined mean at most \(K/2\) over current
edges. Thus the complement of
\(E=\{e:\text{both divergences are at most }K\}\) has at most \(n^2/2\)
edges. This is a finite mean-count bound; the two operations do not use
separate favorable pasts.

Within one output fiber, discard the portion of each \(p_e\) where
\(\log(p_e/Q_{o(e)})>T_{\rm sm}\). The removed mass is at most
\((\KL(p_e\|Q_{o(e)})+1)/T_{\rm sm}\): the negative part of the log-likelihood
sum is bounded by the total mass of \(Q_{o(e)}\). Thus the retained
subdistribution \(F_e\) has mass at least \(1/2\) and is bounded pointwise
by \(e^{T_{\rm sm}}Q_{o(e)}\). Writing \(G=e^{T_{\rm sm}}\), there can be at
most \(8G\) centers with pairwise overlaps \(\sum\min(p_e,p_{e'})\le G^{-2}\).
Indeed \(\sum(\sum_e F_e)^2/Q\) is at least the square of the total mass
and at most \(G\) per diagonal term and \(G^{-1}\) per ordered off-diagonal
term, with sums restricted to \(Q>0\). A maximal packing yields actual
centers in the fiber with overlap at least \(G^{-2}\) with every edge
assigned to them. Label edges by the pair (output, center); both label
budgets are at most \(8G\) times the corresponding output count.

For the selected past, the law is the normalized integer multiplicity
function of all matching past pairs. There are at most \(n^i\) such pairs:
the first word and the list of outputs determine the second word.
The two overlaps to a common center can be realized independently in
the doubled count law for the difference of two past values, giving
return fraction \(G^{-4}\) for the displacement between the original
two edges. This is a single count law per operation, not a law fitted
to each displacement. Copies of an atom \(z\) are encoded by
\(z+jD\) in the additive case or by \(zD^j\) in the multiplicative case;
one rational parameter \(D\) avoids all collisions among the finitely
many encoded atoms, and equal indices carry the counted returns. Thus
\(\card{T_0},\card{Z_0}\le n^{2i}\le n^J\). Keep as \(H\subset A-A\) and
\(R\subset A/A\) all moves with return fraction at least \(p_0=n^{-6\gamma}\)
in the corresponding scalar set. These contain all same-label moves
because \(p_0\le G^{-4}\); \(R=R^{-1}\) and \(1\in R\) by reversing
the return bijection. If both output counts are at most \(n^{2-\varepsilon}\),
the numbers \(g_s,g_p\) of sum and product labels are at most
\(n^{2-15\lambda}\).
The Lean components are \texttt{SmoothingIIDWords},
\texttt{SmoothingIIDGlue}, \texttt{SmoothingGroupMoves}, and
\texttt{SmoothingRationalGraph}.

\subsection{A retained bin and its genuinely weighted kernels}

The full partner ball of \(y\in A\) is \(\mathcal B(y)=A\cap yR\).
Put \(t_{\rm bin}=\lceil 1/\lambda\rceil\). Among its \(t_{\rm bin}+1\)
power bins choose \(D\) meeting the most edges on the second coordinate.
The bin has a common exponent \(\mu\) with
\(n^\mu\le|\mathcal B(y)|\le n^{\mu+\lambda}\) for \(y\in D\).
Delete whole first-coordinate rows below \(d=\lceil n^{1-\lambda}\rceil\).
The remaining graph \(F\) satisfies
\[
 |E|\le(t_{\rm bin}+1)(|F|+nd),\qquad
 |F|\ge c n^2,\quad c=\frac{1}{4(t_{\rm bin}+1)}
\]
for large \(n\), and its nonempty rows have degree at least \(d\).
Maximal disjoint full balls with centers \(c_1,\ldots,c_g\in D\) have
\(g\lceil n^\mu\rceil\le n\); every \(y\in D\) has one assigned center
\(c_j\) with \(y/c_j\in RR\). Both assertions use the full balls in \(A\),
not balls recomputed after taking the bin. In particular
\(g\le n^{1-\mu}\) and \(g\le n\).

Let \(U=\lfloor n^{\mu+\lambda}\rfloor\) and put
\[
 d_R(r)=\card{\{y\in D:y/r\in D\}},\qquad
 d_H(h)=\card{\{y\in D:y-h\in D\}} .
\]
Then \(\sum_{r\in R}d_R(r)\le |D|U\), by counting ordered pairs in
\(D\times D\) and bounding the choices of the second point inside each
full ball. Use \(N=\lfloor n^{3\lambda}\rfloor\) and \(S=8gN^3\).
If \(N\) nonzero \(h\in H\) have \(d_H(h)>S\), each chosen \(h\) gives
\(gN^2\) pairs \((y-h,y)\) whose endpoints are globally distinct:
before any choice fewer than \(2gN^3\) endpoints have been used, each
forbidding at most two pairs in that row. The assigned centers are
the Shifts gauges. Otherwise there are fewer than \(N\) such shifts;
discard their transitions and the additive diagonal.

On the first coordinates of \(F\), set \(\pi(x)=\deg_F(x)/|F|\).
A step samples one incident edge uniformly, then another edge uniformly
in its same sum or product class; it is deleted if the class has size
below \(T=\lceil n^{14\lambda}\rceil\). The flow of each ordered
pair of edges in a retained class of size \(L\) is \(1/(|F|L)\).
This is symmetric under reversing the edge pair, also after the fixed
additive deletions since \(d_H(h)=d_H(-h)\). Both resulting kernels
satisfy detailed balance with the same \(\pi\), but are
\emph{substochastic}. The discarded small classes carry \(\pi\)-mean
row loss at most \(g_sT/|F|\) or \(g_pT/|F|\), respectively.
The additive diagonal costs at most \(1/T\) per row: equal owners and
equal sums force equal partners. For non-diagonal steps the edge-pair
counts from \(x\) to \(x+h\) or \(rx\) are bounded by \(d_H(h)\) or
\(d_R(r)\) respectively; the partner is uniquely determined by the
conserved output and the first partner. Thus the retained additive
kernel is bounded entrywise by \(P_* = S/(dT)\), and the multiplicative
one at ratio \(r\) by \(w(r)=d_R(r)/(dT)\). In particular
\[
 w_{\max}=\frac{|D|}{dT},\qquad
 \sum_{r\in R}w(r)\le \frac{|D|U}{dT}.
\]
The cost of deleting the fewer than \(N\) bad additive shifts is at
most \(Nw_{\max}\) per row. These are counts of ordered physical edge
pairs with their actual weights, not counts of label pairs.

\subsection{Adaptive censorship and the two survival estimates}

One round first multiplies by \(r\in R\) and then adds \(h\in H\).
For a chronological multiplier prefix \(r_1,\ldots,r_j\), let
\(V_0=\{0\}\) and \(V_\ell=r_\ell V_{\ell-1}+H\).
At that prefix call \(r\) bad if for \emph{some} \(z\in\Q\) there are more
than \(C_*=4N^3\) pairs \((v,h)\in V_j\times H\) with \(rv+h=z\).
This tests all targets \(z\), not just the value at the current vertex.
If a positively weighted prefix with \(j<k\) has at least \(N\) bad
ratios, choose \(N\) such ratios and a target \(z\) for each. The corresponding
points \((v,-h)\) are on \(y=rv-z\), with no repetition on either coordinate
within any row. Greedily choose \(N^2\) per row, making each coordinate
globally injective: the two coordinates of each previous point exclude
at most two choices in the next row. This is the Slopes branch.

If that branch does not occur, delete all bad multiplicative steps
adaptively. For each positively weighted prefix there are fewer than
\(N\) such ratios, hence an extra row loss at most \(Nw_{\max}\).
Let \(K_\ell\) be the fixed balanced subkernel at half-step \(\ell\)
and \(\nu_\ell\) the vertex marginal of the adaptively surviving histories
started at \(\pi\). The adaptive rule only removes mass, so
\[
 \nu_{\ell+1}(y)\le \sum_x\nu_\ell(x)K_\ell(x,y)
 \le \pi(y)\sum_x K_\ell(y,x)\le\pi(y).
\]
The middle inequality is inductive and uses detailed balance.
As a result, the base row loss is paid in \(\pi\)-mean and additional
uniform row loss is paid against surviving mass at most one. Nothing
is renormalized and no stationary law is asserted for the adaptive
process. The total \(2k\)-step survival mass is at least one minus the
sum of the respective half-step losses
\[
 \frac{g_pT}{|F|}+Nw_{\max},\qquad
 \frac{g_sT}{|F|}+\frac1T+Nw_{\max}.
\]
Each tends to zero, uniformly in the chosen bin: it is bounded by
\((2/c)n^{-\lambda}+n^{-14\lambda}+2n^{-10\lambda}\).

Conversely, fix the actual start, endpoint and the complete \(k\)-term
ratio word. Subtract the initial point multiplied by the product of those
ratios from the endpoint. Working backwards from the remaining residual,
one has at most \(C_*\) predecessor-residual/shift choices at each round
by the censorship test. The actual starting vertex and the recovered
ratio/shift word determine all intermediate vertices. The conditional
weight per resulting path is at most \(P_*^k\prod_{\ell=1}^k w(r_\ell)\).
Summing over ratio words, over at most \(n\) endpoints, and over the starts
with total initial mass one, bounds survival above by
\[
 n\biggl(C_*P_*\sum_{r\in R}w(r)\biggr)^k
 \le 32^k n^{1-7k\lambda}.
\]
Indeed \(dT\ge n^{1+13\lambda}\) and
\(32gN^6|D|U/(dT)^2\le32n^{-7\lambda}\): the bin exponent \(\mu\)
cancels exactly. No factor for the number of starts or for naming
history-specific bad sets appears. With \(k=4b_0\), \(7k\lambda=7/4\).
The upper bound is less than \(1/2\) for large \(n\), whereas the lower bound
is greater than \(1/2\). The certified finite implementation is in
\texttt{GraphBinPrune}, \texttt{UniformGraphWalk},
\texttt{AdaptiveSurvival}, \texttt{ActualWalkCensor},
\texttt{ActualWalkMain}, and \texttt{BinnedMargin}.

\subsection{Exact return budgets}

A Shifts layout gives a board of size \(|T_0||Z_0|^4\) and return fraction
at least \(p_0^5\): each of the two normalized endpoints factors in \(RR\),
and the shift uses \(H\). A Slopes branch at a prefix of length \(j<k\)
uses the same \(j\) scalar coefficients for all abscissae, obtained by
expanding \(r_jV_{j-1}+H\) through \(V_0=\{0\}\). For each point choose
one expansion; its ordinate lies in \(-H\) and its slope lies in \(R\).
This yields a board of size \(|T_0|^{j+1}|Z_0|\) with fraction
\(p_0^{j+2}\). In these product lifts one must preserve the full tuple
count: the certificate uses injective finite noise encodings of the
additive linear forms and the multiplicative product forms, preserving
the stated returns on the same board. It does not substitute the set
of scalar products or linear sums for the tuple domain.

Both layouts therefore give \(|W|\le n^{(k+1)J}\) and
\(p\ge n^{-6(k+1)\gamma}\), with \(g\le n\le N^B\) for \(B=8b_0\)
eventually. The common-move collision estimate
(Lemma~\ref{lem:returns}) gives energy at least \(p^{2m}/|W|\)
for \emph{every} probability law on this layout. Choose the fixed AC moment
after \(B,k,J\) but before letting \(n\) grow, requiring
\(m\ge 4{,}000{,}000\,b_0(k+1)J\). For \(\rho=1/300000\),
\[
 12(k+1)\gamma+(k+1)J/m <6\lambda\rho .
\]
The positive exponent margin absorbs the fixed loss from
\(N\ge\tfrac12 n^{3\lambda}\). Hence this lower bound eventually
exceeds the upper bound \(N^{-2\rho m}\) for the law supplied by AC.
The final two comparisons are checked in \texttt{BinnedCalibration},
\texttt{FixedMomentReal}, and \texttt{PhysicalReturn}.